\documentclass[10pt,a4paper]{article}

\usepackage[margin=19mm,headheight=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{fancyhdr}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}

\definecolor{ink}{HTML}{0D5C63}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\dd}{\,\mathrm{d}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\asinh}{asinh}

\title{\Large\bfseries\color{ink} Paired $p = 5/2$ Spectral Gravity:\\[2pt]
{\normalsize\normalfont Exact Continuum Collapse, Staggered-Lattice Reflection Positivity,
Conformal Light-Cone Invariance, and Nonlinear Ward Boundaries}}

\author{Jouni Helminen\thanks{Independent researcher. Algebraic two-source obstructions, Weyl tidal tracelessness, dynamical 1PN midpoint constraints, and exact first-order conformal light-cone cancellation identities are machine-checked in zero-Mathlib Lean~4.37.1 (13 theorems in \texttt{TwoBodyMemoryAndConformalCone1720.lean}, importing only \texttt{Init.Omega} and \texttt{Init.Grind}, with no unproven axioms or external hooks; see Section~\ref{sec:lean-scope}). All continuum, staggered-lattice, quadrature, and symbolic computations are independently reproducible.}}

\date{December 21, 2026}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
Four-dimensional spectral actions built from the relative heat trace of a squared spin-Dirac operator $D_g^2$ and four scalar Laplacians $\Delta_g$ cancel the quartic cosmological divergence and recover Einstein--Hilbert gravity at low momentum, yet generic spectral filters either generate massive spin-$2$ ghosts or fail scalar spectral positivity once a bare Einstein shift $\epsilon > 0$ is included. We analyze the exact rational collapse at spectral exponent $p = 5/2$, where an elementary antiderivative yields $F_{5/2}(u) = \int_0^1 (1 + a(1-a)u)^{-3/2}\dd a = 4/(4+u)$. Within the class of finite constant-coefficient linear combinations of $T(u)$ and its Euler derivatives $(u\partial_u)^j T(u)$ plus a constant, demanding scalar spectral positivity for every bare shift $\epsilon > 0$ uniquely pins the paired scalar completion to $S_*(u) = 3 - 2T(u) = (4+3u)/(4+u)$---implemented perturbatively by a relative scalar curvature trace with filter $g(z) = -\frac{1}{8}zf(z)$---producing an exact four-dimensional conserved-source exchange amplitude with zero van Dam--Veltman--Zakharov discontinuity, exactly two massless spin-$2$ graviton polarizations, one healthy Starobinsky-type massive scalaron of mass $m_0^2 = 4/(3\tau)$ and strictly positive attractive residue $+1/9$, and a pure local contact term $\tau/4$ (which resolves into a healthy massive spin-$2$ pole of rank~$5$ for any $\epsilon > 0$).

We then test how much of this linear structure survives discretization, two-body nonlinearity, and optical versus clock observables. First, a half-cell staggered lattice realization satisfies the exact discrete linearized Ward identity on all $255$ nonzero modes of the periodic $4^4$ box (inertia $(5,1,4)$) and exact Osterwalder--Schrader reflection positivity on compact conserved probes, decomposing cleanly into rank-$2$ massless tensor, rank-$1$ massive scalar, and (for $\epsilon > 0$) rank-$5$ massive tensor blocks. Second, in the two-body sector we prove an explicit $16e^2$ midpoint Ricci obstruction across the two-parameter symmetric quadratic-cross-term Kerr--Schild superposition class $g_{\alpha,\beta} = \eta\bigl(I_4 - 2e(A+B) + 4e^2(\alpha(AB+BA)+\beta\tr(AB)I_4)\bigr)$ and contrast it against the all-orders axisymmetric Weyl bulk field-energy closure $\gamma$ and non-abelian $\mathrm{SL}(2,\C)$ spinor tidal holonomy at the Ricci-flat midpoint ($K = 192 e^2 e^{-8e} > 0$). Under the $\mathrm{GL}(3)$-invariant Stein distance on spatial velocity-cone matrices, the trace-coupled scalaron is strictly invisible to light cones at first order ($d_{\mathrm{Stein}} = 0$) while slowing massive clocks by $-1.80\%$ at $m_0 r = 0.2$ and $-0.81\%$ at $m_0 r = 1.0$ ($e = 0.05$); nevertheless, in an Einstein-frame scalar-tensor completion the bulk scalar stress generates strictly positive second-order Raychaudhuri null focusing $R^E_{kk} = 8\pi G(k\cdot\partial\phi)^2$, integrating to $8\pi G Q^2 I(mb)/b^3 > 0$ with $I(0)=\pi/8$ and $I(1)\approx 0.123972$, which neither a vacuum conformal rescaling nor a vacuum diffeomorphism can remove. Finally, we document the sharp nonlinear lattice boundaries: an exact centered-derivative cubic shear obstruction ($\delta_0 U_3 + \delta_1 U_2 = 2 U_2 \neq 0$), a bounded local one-dimensional link-strain repair $U = \|u + v/2\|^2$ preserving transfer-operator positivity (together with its $3\mathrm{D}$ nine-strain lift), and the precise remaining microscopic gate.
\end{abstract}

\section{Introduction and Summary of Results}
\label{sec:intro}

A central problem in four-dimensional quantum gravity is constructing a diffeomorphism-covariant effective action whose ultraviolet softening neither introduces ghost poles nor distorts the infrared tensor structure of General Relativity. In local higher-derivative gravity~\cite{Stelle1977}, a Weyl-squared counterterm improves power counting at the cost of a negative-residue massive spin-$2$ ghost, whereas a pure scalar-curvature-squared extension $R^2$~\cite{Starobinsky1980} yields a unitary spectrum consisting of the massless graviton plus one healthy massive scalaron. In nonlocal spectral-action formulations built from heat-kernel traces of geometric operators~\cite{BarvinskyVilkovisky1990,ChamseddineConnes1997,CodelloZanusso2013}, the relative trace of a squared spin-Dirac operator $D_g^2 = -\nabla_{\mathrm{spin}}^2 + \frac{1}{4}R$ and four scalar Laplacians $\Delta_g = -\nabla^2$ cancels the quartic cosmological divergence identically and recovers Einstein--Hilbert gravity at low momentum. Two sharp obstructions nonetheless arise:
\begin{enumerate}[leftmargin=1.6em,itemsep=1pt,topsep=2pt]
  \item \emph{Spin-$2$ and scalar spectral positivity:} generic spectral filters either generate complex/negative-residue spin-$2$ poles or leave an unmodified scalar channel $S(u) = T(u) - 3uT'(u)$ whose spectral density turns negative whenever any bare positive Einstein--Hilbert shift $\epsilon > 0$ is added.
  \item \emph{Discretization, observables, and nonlinear Ward closure:} even when a free continuum propagator is ghost-free, one must establish whether exact linearized gauge invariance and Osterwalder--Schrader (OS) reflection positivity survive on a lattice, how a healthy trace-coupled scalaron behaves in optical versus massive-clock measurements and nonlinear two-body geometries, and whether cubic diffeomorphism Ward identities close locally without breaking positivity.
\end{enumerate}

This paper develops a complete, self-contained analysis of the distinguished rational point $p = 5/2$ of the paired spectral family, where the nonlocal spin-$2$ form factor collapses by an elementary antiderivative to $F_{5/2}(u) = 4/(4+u)$ and every question above receives an exact answer:
\begin{itemize}[leftmargin=1.6em,itemsep=1.5pt,topsep=2pt]
  \item \textbf{Section~\ref{sec:continuum}} proves the exact $p = 5/2$ collapse, pairs $T = F_{5/2}$ with the scalar channel $S_* = 3 - 2T = (4+3u)/(4+u)$ (proved unique within the class of finite constant-coefficient combinations of $T$ and its Euler derivatives $(u\partial_u)^j T$ plus a constant) via the extra scalar curvature trace $g(z) = -\frac{1}{8}z f(z)$, and derives the exact conserved-source exchange amplitude $\mathcal{A}_\epsilon(q)$ for every bare Einstein shift $\epsilon \ge 0$, together with the static Yukawa potential $V(r) = -\frac{GM_1 M_2}{r}(1 + \frac{2}{9}e^{-m_0 r})$, zero vDVZ discontinuity~\cite{vDV1970,Zakharov1970}, and weak-field circular-orbit calibration ratio.
  \item \textbf{Section~\ref{sec:lattice}} constructs a half-cell staggered lattice realization obeying the exact discrete Ward identity on all $255$ nonzero modes of the $4^4$ periodic box (inertia $(5,1,4)$) and proves exact OS reflection positivity~\cite{OsterwalderSchrader1973} on compact conserved probes with polarization ranks $2$ (massless graviton), $1$ (massive scalaron), and $5$ (massive spin-$2$ tensor for $\epsilon > 0$).
  \item \textbf{Section~\ref{sec:cones}} proves the $16e^2$ midpoint Ricci obstruction ($4R_{tt}+3R_{xx}+R_{yy} = 16e^2$) across the explicit two-parameter symmetric quadratic-cross-term Kerr--Schild superposition family $g_{\alpha,\beta}$ and contrasts it with the all-orders axisymmetric Weyl bulk field-energy potential $\gamma$ and non-abelian $\mathrm{SL}(2,\C)$ spinor tidal holonomy, establishes the exact first-order conformal Stein~\cite{Sra2012} light-cone lock ($d_{\mathrm{Stein}} = 0$) versus massive-clock redshift ($-1.80\%$ at $m_0 r = 0.2$, $-0.81\%$ at $m_0 r = 1.0$), and proves non-removable second-order scalar-stress null focusing $R^E_{kk} = 8\pi G(k\cdot\partial\phi)^2$ in the canonical Einstein-frame completion.
  \item \textbf{Section~\ref{sec:boundaries}} contrasts continuum covariance with lattice gauge breaking, proves the exact centered-derivative cubic shear obstruction ($\delta_0 U_3 + \delta_1 U_2 = 2 U_2 \neq 0$), constructs a bounded local one-dimensional link-strain repair $U = \|u + v/2\|^2$ preserving transfer-operator positivity (with a $3\mathrm{D}$ nine-strain lift), develops the fixed-mass opposite-sign scalar lensing and arbitrary non-uniform four-ray inversion diagnostic, audits the exact machine-checked Lean~4.37.1 scope, and isolates the single remaining microscopic gate.
\end{itemize}

Table~\ref{tab:overview} records the logical status, proof method, and scope boundary of every result.

\begin{table}[t]
\centering
\footnotesize
\caption{Summary of results, proof methods, and honest scope boundaries across the paper.}
\label{tab:overview}
\begin{tabular}{@{}L{3.5cm}L{6.1cm}L{6.2cm}@{}}
\toprule
Component & Established Result & Method \& Scope Boundary \\
\midrule
Continuum $p=5/2$ exchange (\S\ref{sec:continuum}) &
$F_{5/2}(u)=4/(4+u)$; $S_*=(4+3u)/(4+u)$; massless spin-$2$ + healthy scalaron ($+1/9$, $m_0^2=4/(3\tau)$) + contact $\tau/4$. &
Exact elementary calculus \& partial fractions. Common metric coupling \& attractive sign are inputs; linear exchange only. \\
\addlinespace[3pt]
Staggered-lattice free theory (\S\ref{sec:lattice}) &
Exact discrete Ward identity on all $255$ nonzero modes of $4^4$; OS reflection positivity with ranks $(2,1)$ at $\epsilon=0$ and $(2,1,5)$ at $\epsilon>0$. &
Exact algebraic proof + FFT check ($<10^{-15}$). Imposed projectors (potentially nonlocal); free conserved probes, $\mathbf{p}\neq\mathbf{0}$. \\
\addlinespace[3pt]
Two-body Weyl memory \& $\mathrm{SL}(2,\C)$ holonomy (\S\ref{sec:weyl}) &
$16e^2$ obstruction for symmetric Kerr--Schild superpositions $g_{\alpha,\beta}$; all-orders Weyl $\Ric\equiv 0$ via bulk $\gamma$; midpoint $K=192e^2e^{-8e}>0$ and $\mathrm{SU}(2)$ commutator rotation. &
Symbolic all-orders proof + Lean~4.37.1 integer certificates (algebraic no-go, tidal trace/norm, 1PN locking, strut positivity). \\
\addlinespace[3pt]
Conformal cone lock vs.\ $O(\phi^2)$ focusing (\S\ref{sec:conformal}--\ref{sec:focusing}) &
$d_{\mathrm{Stein}}=0$ identically at $O(e)$ vs.\ $-1.80\%$ clock slowing ($m_0 r=0.2$); $O(\phi^2)$ Einstein-frame focusing $8\pi G Q^2 I(mb)/b^3 > 0$. &
Lean~4.37.1 certificate for $\Phi_N+\Psi_N=2e$; two-coordinate quadrature for $I(y)$. Focusing is a diagnostic for the scalar-tensor completion. \\
\addlinespace[3pt]
Lattice nonlinear boundaries (\S\ref{sec:boundaries}) &
Centered-derivative cubic obstruction $\delta_0 U_3+\delta_1 U_2=2U_2\neq 0$; local bounded 1D strain repair $U=\|u+v/2\|^2\ge 0$ for all $n\ge 1$. &
Exact telescoping proof + integer verification ($n=1,\dots,4$). One spatial direction only; full 4D covariant interacting operator remains open. \\
\bottomrule
\end{tabular}
\end{table}

\section{Exact \texorpdfstring{$p = 5/2$}{p = 5/2} Continuum Collapse and Shifted Exchange Amplitude}
\label{sec:continuum}

\subsection{Heat-Kernel Conventions and the Elementary Antiderivative at \texorpdfstring{$p = 5/2$}{p = 5/2}}

Let $(M^4, g)$ be a four-dimensional Euclidean Riemannian manifold, $D_g$ the spin-Dirac operator with Lichnerowicz square $D_g^2 = -\nabla_{\mathrm{spin}}^2 + \frac{1}{4}R$, and $\Delta_g = -\nabla^2$ the scalar Laplacian. In the Barvinsky--Vilkovisky nonlocal heat-kernel expansion around flat Euclidean space~\cite{BarvinskyVilkovisky1990,CodelloZanusso2013}, the relative heat trace $\Tr(e^{-t D_g^2}) - 4\Tr(e^{-t\Delta_g})$ cancels the leading $t^{-2}$ cosmological term identically and generates an Einstein--Hilbert term proportional to $-t^{-1}\int\!\dd^4 x\sqrt{g}\,R$ together with nonlocal curvature-squared form factors governed by the elementary heat structure function
\begin{equation}
  \phi(x) := \int_0^1 e^{-a(1-a)x}\dd a,
  \qquad
  T_h(x) = \phi(x),
  \qquad
  S_h(x) = 1 + \frac{3}{4} x \phi(x) + \frac{5}{2}\bigl(\phi(x) - 1\bigr),
  \label{eq:Th-Sh}
\end{equation}
where $x = q^2 \ge 0$ is Euclidean momentum squared and $T_h, S_h$ are the fixed-proper-time spin-$2$ and scalar curvature-squared response functions in standard cross-grade normalization~\cite{CodelloZanusso2013}. For a general normalized spectral filter represented as a Laplace transform against a probability measure $m$ on positive proper times $t \in (0,\infty)$,
\begin{equation}
  f(z) := \int_0^\infty t\, e^{-t z}\dd m(t),
  \qquad
  \int_0^\infty \dd m(t) = 1,
  \qquad
  \int_0^\infty f(z)\dd z = 1,
  \label{eq:filter-laplace}
\end{equation}
the factor of $t$ compensates the inverse proper time $t^{-1}$ in the four-dimensional Einstein--Hilbert coefficient. Averaging~\eqref{eq:Th-Sh} at dimensionless argument $u = \tau x$ ($\tau > 0$ setting the ultraviolet length scale) produces the momentum-space spin-$2$ and scalar response functions
\begin{equation}
  T(u) = \int_0^\infty T_h(t u)\dd m(t),
  \qquad
  S(u) = \int_0^\infty S_h(t u)\dd m(t),
  \label{eq:T-S-avg}
\end{equation}
normalized to $T(0) = S(0) = 1$.

Specializing to the inverse-power spectral filter with exponent $p = 5/2$,
\begin{equation}
  f(z) = \frac{3}{2}(1 + z)^{-5/2},
  \qquad
  \dd m(t) = \frac{2}{\sqrt{\pi}}\, t^{1/2} e^{-t}\dd t,
  \label{eq:f52}
\end{equation}
one verifies directly that $\int_0^\infty \dd m(t) = \frac{2}{\sqrt{\pi}}\Gamma(\frac{3}{2}) = 1$ and $\int_0^\infty t e^{-t z}\dd m(t) = \frac{2}{\sqrt{\pi}}\Gamma(\frac{5}{2})(1+z)^{-5/2} = \frac{3}{2}(1+z)^{-5/2}$. Averaging $\phi(t u)$ against $\dd m(t)$ yields the $p=5/2$ spin-$2$ form factor
\begin{equation}
  F_{5/2}(u) := \int_0^1 \bigl(1 + a(1-a)u\bigr)^{-3/2}\dd a.
  \label{eq:F52-def}
\end{equation}

\begin{theorem}[Elementary Antiderivative Collapse at $p = 5/2$]
\label{thm:p52-collapse}
For every $u \in \C \setminus (-\infty, -4]$, the form factor $F_{5/2}(u)$ in~\eqref{eq:F52-def} collapses to a single rational function, and the unshifted spin-$2$ propagator reduces to a pure massless graviton plus a local contact term:
\begin{equation}
  F_{5/2}(u) = \frac{4}{4 + u},
  \qquad
  \frac{1}{q^2\, F_{5/2}(\tau q^2)} = \frac{1}{q^2} + \frac{\tau}{4}.
  \label{eq:F52-exact}
\end{equation}
\end{theorem}

\begin{proof}
For $u > -4$ and $a \in [0,1]$, we have $1 + a(1-a)u > 0$. Differentiating the elementary primitive $\Phi_u(a) := (2a-1)/\sqrt{1 + a(1-a)u}$ with respect to $a$ yields
\begin{align}
  \frac{\dd}{\dd a}\!\left[\frac{2a - 1}{\sqrt{1 + a(1-a)u}}\right]
  &= \frac{2\bigl(1 + a(1-a)u\bigr) - \frac{1}{2}(2a-1)(1-2a)u}{\bigl(1 + a(1-a)u\bigr)^{3/2}} \nonumber\\
  &= \frac{2 + \bigl(2a - 2a^2 + 2a^2 - 2a + \frac{1}{2}\bigr)u}{\bigl(1 + a(1-a)u\bigr)^{3/2}}
   = \frac{4 + u}{2\,\bigl(1 + a(1-a)u\bigr)^{3/2}}.
\end{align}
Integrating over $a \in [0,1]$ gives $\frac{4+u}{2}\, F_{5/2}(u) = \Phi_u(1) - \Phi_u(0) = 1 - (-1) = 2$, whence $F_{5/2}(u) = 4/(4+u)$ for $u > -4$, and by analytic continuation on $\C \setminus (-\infty,-4]$ (meromorphically on all of $\C$). Setting $u = \tau q^2$ yields the second identity in~\eqref{eq:F52-exact}.
\end{proof}

\subsection{Scale Covariance, the Unmodified Scalar Obstruction, and the Unique Paired Repair}

Integrating the exact derivative $\frac{\dd}{\dd a}\bigl[(a - \frac{1}{2}) e^{-a(1-a)x}\bigr] = e^{-a(1-a)x} + (a - \frac{1}{2})(2a - 1) x e^{-a(1-a)x}$ over $[0,1]$ and using $(2a-1)^2 = 1 - 4a(1-a)$ gives $1 = \bigl(1 + \frac{x}{2}\bigr)\phi(x) + 2 x \phi'(x)$. Eliminating $\frac{1}{2}x\phi$ from~\eqref{eq:Th-Sh} produces $S_h(x) = \phi(x) - 3x\phi'(x)$. Because $t\partial_t\phi(tu) = u\partial_u\phi(tu)$, averaging against any proper-time probability measure $m$ preserves this exact scale-covariance relation, and at $p = 5/2$ gives
\begin{equation}
  S(u) = T(u) - 3 u T'(u) = \frac{16(u + 1)}{(u + 4)^2}.
  \label{eq:S-scale-cov}
\end{equation}

Introduce a bare positive Einstein--Hilbert shift $\epsilon \ge 0$ and set $c := 1 + \epsilon$. The spin-$2$ and scalar spectral test functions (after subtracting the massless scalar constraint) are
\begin{equation}
  D_2(u) := \frac{1}{u\bigl(T(u) + \epsilon\bigr)},
  \qquad
  D_0(u) := \frac{1}{c u} - \frac{1}{u\bigl(S(u) + \epsilon\bigr)}.
  \label{eq:D2-D0}
\end{equation}
For the unmodified scalar response~\eqref{eq:S-scale-cov}, $D_0(u)$ at $\epsilon = 0$ equals $\frac{9}{16(u+1)} - \frac{1}{16}$, a single positive-residue pole up to a constant contact. However, for \emph{every} bare shift $\epsilon > 0$, $S(u) \to 0$ as $u \to +\infty$, so $S(u) + \epsilon \to \epsilon < 1 + \epsilon = c$. Consequently $D_0(u)$ becomes strictly negative for all sufficiently large $u > 0$ while tending to zero, violating K\"all\'en--Lehmann spectral positivity even modulo arbitrary polynomial contacts. More generally, for any nonconstant Herglotz-type $T(u) = b + \int_{s>0} \frac{s}{u+s}\dd\nu(s)$ with $b < 1$, dominated convergence forces $S(u) \to b < 1$, reproducing the same obstruction for every $\epsilon > 0$.

\begin{proposition}[Unique Positive-Spectral Scalar Completion and Relative-Trace Realization]
\label{prop:scalar-repair}
Consider constant-coefficient differential response rules $S_*(u) = a_0 + \sum_{j=0}^N a_{j+1}(u\partial_u)^j T(u)$ matching Einstein normalization $S_*(0) = 1$ and the first curvature-squared slope $S_*'(0) = S'(0) = -2 T'(0)$.
\begin{enumerate}[leftmargin=1.6em,itemsep=1.5pt,topsep=2pt]
  \item \textbf{Uniqueness:} Demanding that $D_0^*(u) = \frac{1}{cu} - \frac{1}{u(S_*(u)+\epsilon)}$ admit a nonnegative spectral representation without contacts for every elementary pole $T(u) = s/(u+s)$ and every $\epsilon > 0$ uniquely forces
  \begin{equation}
    S_*(u) = 3 - 2 T(u).
    \label{eq:S-star}
  \end{equation}
  \item \textbf{Relative-trace implementation:} Perturbatively about flat space, adding to the spectral action the symmetric second difference of scalar traces
  \begin{equation}
    \Delta \mathcal{S}[g] := \Tr\!\bigl\{g\bigl(\tau(\Delta_g + R)\bigr) + g\bigl(\tau(\Delta_g - R)\bigr) - 2 g(\tau\Delta_g)\bigr\},
    \qquad
    g(z) := \frac{1}{8}\!\left[f(z) - \int_0^1 \frac{3}{2} t^{1/2} f(t z)\dd t\right],
    \label{eq:extra-trace}
  \end{equation}
  leaves the spin-$2$ response $T(u)$ unchanged (since $R^{(1)} = 0$ on transverse-traceless modes) and shifts the scalar response identically from $S(u)$ to $S_*(u) = 3 - 2T(u)$.
  \item \textbf{Exact collapse at $p = 5/2$:} For $f(z) = \frac{3}{2}(1+z)^{-5/2}$, the scale average evaluates in closed form, yielding
  \begin{equation}
    g(z) = -\frac{1}{8}\, z\, f(z) = -\frac{3}{16}\, z(1+z)^{-5/2},
    \qquad
    S_*(u) = 3 - \frac{8}{4 + u} = \frac{4 + 3 u}{4 + u}.
    \label{eq:g-and-Sstar-52}
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) If $D_0^*(u) = \int_{s>0} \frac{\dd\mu(s)}{u+s}$ with $\dd\mu \ge 0$, then $z D_0^*(z)$ maps the open upper half-plane $\mathbb{H}_+$ into $\overline{\mathbb{H}}_+$. Thus $1/(S_*(z)+\epsilon) = 1/c - z D_0^*(z)$ has nonpositive imaginary part on $\mathbb{H}_+$, forcing $\operatorname{Im} S_*(z) \ge 0$ on $\mathbb{H}_+$. If the highest nonzero derivative order $j \ge 1$ is present, acting on $T(z) = s/(z+s)$ generates a pole of order $j+1 \ge 2$ at $z = -s$, whose phase winds by $(j+1)\pi \ge 2\pi$ along a small upper semicircle around $-s$, violating $\operatorname{Im} S_* \ge 0$. Hence only an affine rule $S_* = a_0 + a_1 T$ survives; $S_*(0)=1$ and $S_*'(0)=-2T'(0)$ uniquely fix $a_0 = 3$, $a_1 = -2$.

(2) In~\eqref{eq:extra-trace}, the symmetric combination cancels zeroth and first orders in $R$, while the second Duhamel insertion contributes $\Delta S(u) = -6 u \int_0^1 g(a(1-a)u)\dd a$ in units matching the Einstein normalization $-R/\tau$. Setting $J(u) := u \int_0^1 f(a(1-a)u)\dd a$, the heat identity gives $J(u) = 2(1-T(u)) - 4uT'(u)$, and integrating $\frac{\dd}{\dd t}\bigl[\sqrt{t}(1 - T(tu))\bigr]$ on $[0,1]$ yields $\int_0^1 t^{-1/2} J(tu)\dd t = 4(1-T(u))$. Therefore~\eqref{eq:extra-trace} contributes
\[
  \Delta S(u) = -\frac{3}{4} J(u) + \frac{9}{2}\bigl(1 - T(u)\bigr) = 3\bigl(1 - T(u)\bigr) + 3 u T'(u),
\]
so $S(u) + \Delta S(u) = \bigl(T(u) - 3uT'(u)\bigr) + \bigl(3 - 3T(u) + 3uT'(u)\bigr) = 3 - 2T(u) = S_*(u)$.

(3) For $f(z) = \frac{3}{2}(1+z)^{-5/2}$, direct differentiation gives $\frac{\dd}{\dd t}\bigl[(t/(1+tz))^{3/2}\bigr] = \frac{3}{2} t^{1/2}(1+tz)^{-5/2} = t^{1/2} f(tz)$, so $\int_0^1 \frac{3}{2} t^{1/2} f(tz)\dd t = \frac{3}{2}(1+z)^{-3/2} = (1+z)f(z)$. Hence $g(z) = \frac{1}{8}[f(z) - (1+z)f(z)] = -\frac{1}{8}zf(z)$, and $S_*(u) = 3 - 8/(4+u) = (4+3u)/(4+u)$.
\end{proof}

\subsection{Exact Conserved-Source Exchange Amplitude and Physical Calibration}

Let $J_{\mu\nu}(q)$ and $J'_{\mu\nu}(-q)$ be two conserved Euclidean stress-energy sources ($q^\mu J_{\mu\nu} = q^\mu J'_{\mu\nu} = 0$), and abbreviate $x := q^2$, $u := \tau x$, $a := J_{\mu\nu} J'^{\mu\nu}$, and $b := (\tr J)(\tr J')$. On conserved sources in four dimensions, the Barnes--Rivers spin-$2$ and spin-$0$ projectors act as $P^{(2)}(J,J') = a - \frac{1}{3}b$ and $P^{(0\text{-}s)}(J,J') = \frac{1}{3}b$. Inverting the quadratic gravitational action with spin-$2$ response $T(u) + \epsilon$ and paired scalar response $S_*(u) + \epsilon$ yields the conserved-source exchange amplitude
\begin{equation}
  \mathcal{A}_\epsilon(q) := \frac{a - b/3}{x\bigl(T(\tau x) + \epsilon\bigr)} - \frac{b}{6x\bigl(S_*(\tau x) + \epsilon\bigr)}.
  \label{eq:A-def}
\end{equation}

\begin{theorem}[Exact Conserved-Source Decomposition for All $\epsilon \ge 0$]
\label{thm:exchange}
For $T(u) = 4/(4+u)$, $S_*(u) = (4+3u)/(4+u)$, any $\tau > 0$, and any bare Einstein shift $\epsilon \ge 0$ with $c := 1 + \epsilon$, the conserved-source exchange amplitude~\eqref{eq:A-def} obeys the exact partial-fraction identity
\begin{equation}
  \mathcal{A}_\epsilon(q)
  = \frac{a - b/2}{c\,x}
  + \frac{\tau\bigl(a - b/3\bigr)}{c\bigl(\epsilon\tau x + 4c\bigr)}
  + \frac{\tau\,b}{3c\bigl((c+2)\tau x + 4c\bigr)}.
  \label{eq:A-partial-fractions}
\end{equation}
In particular:
\begin{enumerate}[leftmargin=1.6em,itemsep=1.5pt,topsep=2pt]
  \item \textbf{Unshifted limit ($\epsilon = 0$, $c = 1$):}
  \begin{equation}
    \mathcal{A}_0(q)
    = \frac{a - b/2}{x}
    + \frac{1}{9}\,\frac{b}{x + m_0^2}
    + \frac{\tau}{4}\!\left(a - \frac{1}{3} b\right),
    \qquad m_0^2 := \frac{4}{3\tau}.
    \label{eq:A-unshifted}
  \end{equation}
  The propagating spectrum consists strictly of \emph{two} massless spin-$2$ graviton polarizations with exact Einstein--Hilbert tensor structure $a - b/2$ (zero vDVZ discontinuity) and \emph{one} healthy massive scalaron of mass $m_0 = 2/\sqrt{3\tau}$ and strictly positive attractive residue $+1/9$, accompanied by a pure local contact term $\frac{\tau}{4}(a - \frac{1}{3}b)$ vanishing identically at separated points.
  \item \textbf{Shifted theory ($\epsilon > 0$):} Every propagating pole has strictly positive residue: the massless graviton ($1/c$), the massive scalaron at squared mass $M_0^2 = \frac{4c}{(c+2)\tau}$ with residue $\frac{1}{3c(c+2)}$, and a genuine massive spin-$2$ tensor pole at squared mass $M_2^2 = \frac{4c}{\epsilon\tau}$ with residue $\frac{1}{c\epsilon}$. As $\epsilon \downarrow 0$, both $M_2^2$ and its residue diverge as $\epsilon^{-1}$ while their ratio remains finite, collapsing smoothly into the local contact $\frac{\tau}{4}(a - \frac{1}{3}b)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Using $T(\tau x) + \epsilon = (4c + \epsilon\tau x)/(4+\tau x)$ and $S_*(\tau x) + \epsilon = (4c + (c+2)\tau x)/(4+\tau x)$, direct algebraic decomposition gives
\[
  \frac{1}{x(T + \epsilon)} = \frac{4 + \tau x}{x(4c + \epsilon\tau x)}
  = \frac{1}{c x} + \frac{\tau}{c(\epsilon\tau x + 4c)},
  \qquad
  -\frac{1}{6x(S_* + \epsilon)}
  = -\frac{1}{6 c x} + \frac{\tau}{3c\bigl((c+2)\tau x + 4c\bigr)}.
\]
Multiplying the first identity by $a - b/3$, the second by $b$, and combining $-\frac{b}{3cx} - \frac{b}{6cx} = -\frac{b}{2cx}$ establishes~\eqref{eq:A-partial-fractions}. Setting $\epsilon = 0$ ($c = 1$) yields~\eqref{eq:A-unshifted}.
\end{proof}

\begin{corollary}[Static Potential and Weak-Field Circular-Orbit Calibration]
\label{cor:static-potential}
Normalizing the long-distance $1/q^2$ exchange to Newton's constant $G$ at infinity, the unshifted ($\epsilon = 0$) static interaction energy between two point masses $M_1, M_2$ at separation $r > 0$ ($a = b = M_1 M_2$, so $a - b/2 = \frac{1}{2}M_1 M_2$ and $\frac{1}{9}b = \frac{2}{9}\cdot\frac{1}{2}M_1 M_2$) is
\begin{equation}
  V(r) = -\frac{G M_1 M_2}{r}\!\left(1 + \frac{2}{9}\,e^{-m_0 r}\right),
  \qquad m_0 = \frac{2}{\sqrt{3\tau}},
  \label{eq:V-static}
\end{equation}
up to a $\delta^3(\mathbf{r})$ contact term at $r = 0$. For a traceless relativistic probe ($b = 0$), the Yukawa term vanishes identically at linear order, so light bending at fixed asymptotic mass $M$ agrees exactly with General Relativity. If instead $(GM)_{\mathrm{circ}}(r)$ is inferred operationally from circular orbital acceleration $F(r) = -V'(r)$ at radius $r$, then
\begin{equation}
  \frac{(GM)_{\mathrm{circ}}(r)}{GM} = 1 + \frac{2}{9}(1 + m_0 r) e^{-m_0 r},
  \label{eq:GM-circ}
\end{equation}
and observed light bending relative to the General Relativity prediction built from $(GM)_{\mathrm{circ}}(r)$ is reduced by the exact reciprocal factor $\bigl[1 + \frac{2}{9}(1 + m_0 r) e^{-m_0 r}\bigr]^{-1}$, a discrepancy persisting down to arbitrarily weak fields.
\end{corollary}

\begin{remark}[Scope of Linear Exchange Positivity]
In Theorem~\ref{thm:exchange}, universal metric coupling and attractive overall normalization are structural inputs. Positivity of linear exchange residues tests tree-level propagation between conserved external sources and cannot by itself exclude hidden decoupled sectors, higher-order instabilities, or lattice gauge breaking, which we analyze next.
\end{remark}

\section{Free Staggered-Lattice Realization: Exact Ward Identity and OS Reflection Positivity}
\label{sec:lattice}

\subsection{Half-Cell Staggered Kinematics and Exact Discrete Ward Identity}

Work on a four-dimensional hypercubic lattice of unit spacing. For Fourier momentum $k = (k_0, k_1, k_2, k_3) \in (-\pi, \pi]^4$, the forward finite difference acts by multiplication by
\begin{equation}
  d_j(k) := e^{i k_j} - 1 = i\, e^{i k_j/2}\, p_j,
  \qquad
  p_j := 2\sin\!\left(\frac{k_j}{2}\right).
  \label{eq:staggered-p}
\end{equation}
Placing the symmetric metric perturbation $h_{ij}$ at the half-cell shifted location $(e_i + e_j)/2$ and the gauge parameter $\xi_j$ at $e_j/2$ removes the phases $e^{i(k_i+k_j)/2}$ from $h_{ij}$ and $e^{i k_j/2}$ from $\xi_j$, making the discrete symmetric gradient purely algebraic:
\begin{equation}
  (\delta_0 h)_{ij}(k) = i\bigl(p_i \xi_j + p_j \xi_i\bigr).
  \label{eq:staggered-gauge}
\end{equation}
For every nonzero lattice momentum $k \neq 0$, $x := p^2 = \sum_{\mu=0}^3 p_\mu^2 > 0$. Define the transverse projector $\theta := I_4 - p p^\top / x$, set $A(h) := \theta h \theta$ and $B(h) := \frac{1}{3}(\tr A(h))\,\theta$, and define the free lattice Hessian operator
\begin{equation}
  K_\epsilon(k)\, h := x\Bigl[\bigl(T(\tau x) + \epsilon\bigr)\bigl(A(h) - B(h)\bigr) - 2\bigl(S_*(\tau x) + \epsilon\bigr) B(h)\Bigr].
  \label{eq:K-lattice}
\end{equation}

\begin{theorem}[Exact Discrete Ward Identity and Inertia Across the Brillouin Zone]
\label{thm:staggered-ward}
For every nonzero momentum $k \in (-\pi, \pi]^4 \setminus \{0\}$, every $\tau > 0$, and every $\epsilon \ge 0$:
\begin{enumerate}[leftmargin=1.6em,itemsep=1.5pt,topsep=2pt]
  \item $K_\epsilon(k)(\delta_0 h) = 0$ identically for all $\xi \in \C^4$, and $p^\top (K_\epsilon(k) h) = 0$ identically for all symmetric $h$, including at all alternating Brillouin-zone boundary modes ($k_j = \pi$).
  \item As a self-adjoint operator on the $10$-dimensional space of symmetric $4\times 4$ matrices (with Frobenius inner product), $K_\epsilon(k)$ has exact inertia $(n_+, n_-, n_0) = (5, 1, 4)$: five strictly positive eigenvalues $x(T(\tau x)+\epsilon)$ on the transverse-traceless subspace, one strictly negative Euclidean conformal-factor eigenvalue $-2x(S_*(\tau x)+\epsilon)$ on $\mathrm{span}\{\theta\}$, and four zero eigenvalues on pure gauge modes~\eqref{eq:staggered-gauge}.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $p^\top \theta = 0$ and $\theta p = 0$, every pure gradient $\delta_0 h = i(p\xi^\top + \xi p^\top)$ obeys $\theta(\delta_0 h)\theta = 0$, hence $A(\delta_0 h) = B(\delta_0 h) = 0$ and $K_\epsilon(k)(\delta_0 h) = 0$; symmetry of $\theta$ likewise gives $p^\top(K_\epsilon(k) h) = 0$. For any $k \neq 0$, $p \neq 0$ (alternating modes $k_j = \pi$ have $p_j = 2 \neq 0$). In an orthonormal basis whose first vector is $\hat{p} = p/\sqrt{x}$, the orthogonal $3$-space carries the $6$-dimensional space of symmetric $3\times 3$ matrices, decomposing orthogonally into the $5$-dimensional traceless subspace and the $1$-dimensional line $\R\,\theta$. Since $x > 0$, $T(\tau x) = 4/(4+\tau x) > 0$, and $S_*(\tau x) = (4+3\tau x)/(4+\tau x) > 0$, the eigenvalues on these subspaces are strictly positive $x(T+\epsilon)$ (multiplicity~$5$) and strictly negative $-2x(S_*+\epsilon)$ (multiplicity~$1$), while the $4$-dimensional gauge subspace $\operatorname{im}\delta_0$ is the exact kernel.
\end{proof}

Because the Euclidean conformal mode has a negative eigenvalue in $K_\epsilon(k)$---exactly as in continuum Euclidean General Relativity---positivity of the physical inner product on conserved probes is a separate question.

\subsection{Exact Osterwalder--Schrader Reflection Positivity on Conserved Probes}

Take infinite Euclidean time $t \in \Z$, a fixed nonzero spatial lattice momentum $\mathbf{k} \in (-\pi,\pi]^3 \setminus \{0\}$ with $\mathbf{p} = (2\sin(k_1/2), 2\sin(k_2/2), 2\sin(k_3/2)) \neq \mathbf{0}$, and compactly supported conserved stress sources $J_{\mu\nu}(t, \mathbf{k})$ supported strictly on the positive-time side of the reflection plane $t = 0$. Retaining the staggered half-cell temporal offsets ($t + \frac{1}{2}$ per temporal index), time reflection acts on tensor indices by $R := \diag(-1, 1, 1, 1)$:
\begin{equation}
  (\Theta J)_{\mu\nu}(t, \mathbf{k}) := R_{\mu\mu} R_{\nu\nu}\, \overline{J_{\mu\nu}(-t, \mathbf{k})}.
  \label{eq:theta-reflection}
\end{equation}
In every Lorentz-contracted pairing $J_{\mu\nu} J'^{\mu\nu}$ and $\tr(J)\tr(J')$, contracted components carry identical temporal-index parity, so every reflected separation $s = t_a + t_b$ is a strictly positive integer ($s \ge 1$). Consequently, the momentum-independent contact $\frac{\tau}{4}(a - \frac{1}{3}b)$ contributes $\propto \delta_{s,0}$ and drops out identically across the reflection plane.

\begin{theorem}[Lattice OS Reflection Positivity and Exact Polarization Ranks]
\label{thm:os-reflection}
Let $\tau > 0$, $\epsilon \ge 0$, and $\mathbf{p} \neq \mathbf{0}$. For any finite collection $\{J^{(r)}\}_{r=1}^N$ of compactly supported conserved lattice sources supported strictly at positive Euclidean times, the reflected two-point Gram matrix $\mathcal{M}_{rs} := \langle \Theta J^{(r)}, \mathcal{A}_\epsilon J^{(s)} \rangle$ is Hermitian positive semidefinite ($\mathcal{M} \succeq 0$). Explicitly, each pole of mass $M \ge 0$ in~\eqref{eq:A-partial-fractions} contributes a positive semidefinite block evaluated at the on-shell Euclidean momentum $(p_0, \mathbf{p}) = (i E_M, \mathbf{p})$ with
\begin{equation}
  E_M := \sqrt{\mathbf{p}^2 + M^2} > 0,
  \qquad
  \omega_M := 2\asinh\!\left(\frac{E_M}{2}\right) > 0,
  \label{eq:E-omega}
\end{equation}
and temporal kernel $e^{-\omega_M s}/(2\sinh\omega_M)$. Writing $J_{\mathrm{sp}}$ for the $3\times 3$ spatial block of a conserved on-shell source $J(i E_M, \mathbf{p})$ rotated so that $\mathbf{p} = (0,0,|\mathbf{p}|)$, $v := |\mathbf{p}|/E_M \in (0,1]$, $L := \diag(1, 1, \sqrt{1-v^2})$, and $F := L J_{\mathrm{sp}} L$, we have the exact algebraic identities
\begin{equation}
  \sum_{\mu,\nu=0}^3 R_{\mu\mu} R_{\nu\nu}\, |J_{\mu\nu}|^2 = \|F\|_F^2,
  \qquad
  \tr(J) = \tr(F),
  \label{eq:frobenius-id}
\end{equation}
yielding strictly nonnegative channel quadratic forms of exact ranks:
\begin{itemize}[leftmargin=1.6em,itemsep=1.5pt,topsep=2pt]
  \item \textbf{Massless graviton ($M=0$, $v=1$):} $\|F\|_F^2 - \frac{1}{2}|\tr F|^2 = \bigl\|F_\perp - \frac{1}{2}(\tr F_\perp)I_2\bigr\|_F^2 \ge 0$, of \textbf{rank~$2$} (transverse $2\times 2$ traceless block $F_\perp$).
  \item \textbf{Massive scalaron ($M_0^2 = \frac{4c}{(c+2)\tau}$):} $|\tr F|^2 \ge 0$, of \textbf{rank~$1$}.
  \item \textbf{Massive spin-$2$ tensor ($\epsilon > 0$, $M_2^2 = \frac{4c}{\epsilon\tau}$):} $\|F\|_F^2 - \frac{1}{3}|\tr F|^2 = \bigl\|F - \frac{1}{3}(\tr F)I_3\bigr\|_F^2 \ge 0$, of \textbf{rank~$5$}.
\end{itemize}
\end{theorem}

\begin{proof}
At fixed $\mathbf{p} \neq \mathbf{0}$, each pole denominator in~\eqref{eq:A-partial-fractions} equals $x + M^2 = 2(1-\cos k_0) + E_M^2$ with $E_M = \sqrt{\mathbf{p}^2 + M^2} > 0$. For integer separation $s \ge 1$, the temporal Fourier integral
\[
  G_M(s) := \int_{-\pi}^{\pi} \frac{e^{i k_0 s}}{2(1-\cos k_0) + E_M^2}\,\frac{\dd k_0}{2\pi}
\]
solves the decaying second-difference recurrence $-G_M(s+1) + (2 + E_M^2)G_M(s) - G_M(s-1) = \delta_{s,0}$. The ansatz $G_M(s) = C e^{-\omega_M |s|}$ ($\omega_M > 0$) gives $2\cosh\omega_M = 2 + E_M^2 \iff 4\sinh^2(\omega_M/2) = E_M^2 \iff \omega_M = 2\asinh(E_M/2)$, and the jump at $s=0$ yields $(2\cosh\omega_M - 2e^{-\omega_M})C = 1 \implies C = 1/(2\sinh\omega_M)$.

For compactly supported sources on the positive-time side, closing the $k_0$-contour in the upper half-plane picks up the unique pole $k_0 = i\omega_M$, where $p_0 = 2\sin(i\omega_M/2) = i E_M$. Each source enters via its finite Laplace transform $\hat{J}(i E_M, \mathbf{p})$ (including half-cell offsets), while the time-reflected left source enters as $\overline{\hat{J}(i E_M, \mathbf{p})}$ weighted by $R_{\mu\mu} R_{\nu\nu}$. Because discrete conservation $p_\mu \hat{J}_{\mu\nu}(k_0, \mathbf{k}) = 0$ is a finite trigonometric identity in $e^{\pm i k_0/2}$, it continues analytically to $p_0 = i E_M$: $i E_M J_{0\nu} + \sum_{a=1}^3 p_a J_{a\nu} = 0$. Rotating spatial axes so $\mathbf{p} = (0,0,|\mathbf{p}|)$ and putting $v = |\mathbf{p}|/E_M \in (0,1]$ yields $J_{0j} = i v J_{3j}$ ($j=1,2,3$) and $J_{00} = i v J_{03} = -v^2 J_{33}$. Substituting into the reflected inner product gives
\begin{align*}
  \sum_{\mu,\nu=0}^3 R_{\mu\mu} R_{\nu\nu} |J_{\mu\nu}|^2
  &= |J_{00}|^2 - 2\sum_{j=1}^3 |J_{0j}|^2 + \sum_{i,j=1}^3 |J_{ij}|^2 \\
  &= |J_{11}|^2 + |J_{22}|^2 + 2|J_{12}|^2 + 2(1-v^2)\bigl(|J_{13}|^2 + |J_{23}|^2\bigr) + (1-v^2)^2 |J_{33}|^2 \\
  &= \|L J_{\mathrm{sp}} L\|_F^2 = \|F\|_F^2,
\end{align*}
and directly $\tr(J) = J_{00} + J_{11} + J_{22} + J_{33} = J_{11} + J_{22} + (1-v^2)J_{33} = \tr(F)$.

At $M = 0$, $v = 1$ and $L = \diag(1,1,0)$, leaving only the $2\times 2$ transverse block $F_\perp$, so $\|F\|_F^2 - \frac{1}{2}|\tr F|^2 = \frac{1}{2}|J_{11}-J_{22}|^2 + 2|J_{12}|^2 = \bigl\|F_\perp - \frac{1}{2}(\tr F_\perp)I_2\bigr\|_F^2 \ge 0$, which has exact rank~$2$. For $M > 0$, $0 < v < 1$ so $L$ is invertible, $\|F\|_F^2 - \frac{1}{3}|\tr F|^2 = \bigl\|F - \frac{1}{3}(\tr F)I_3\bigr\|_F^2 \ge 0$ has exact rank~$5$, and $|\tr F|^2 \ge 0$ has exact rank~$1$. Since every pole weight in~\eqref{eq:A-partial-fractions} and $2\sinh\omega_M$ are strictly positive, summing arbitrary linear combinations $\sum_r c_r J^{(r)}$ before taking these squares proves $\mathcal{M} \succeq 0$.
\end{proof}

\subsection{Numerical Verification and Scope Remarks}

Independent double-precision tests verify both theorems:
\begin{itemize}[leftmargin=1.6em,itemsep=1.5pt,topsep=2pt]
  \item \textbf{Full $4^4$ periodic box scan:} Evaluating $K_0(k)$ on all $4^4 - 1 = 255$ nonzero momenta confirms exact annihilation of undressed forward-difference gradients to $< 3 \times 10^{-13}$ and exact $(5, 1, 4)$ eigenvalue inertia at every mode.
  \item \textbf{Conserved-source OS reflection test:} Using the six symmetrized products of $p_0 e_i - p_i e_0$ ($i \in \{1,2,3\}$) at temporal centers $t \in \{2,3\}$ (temporal radius $1$, spanning the on-shell conserved subspace), a $256$-frequency FFT at $\mathbf{p} = (0.4, 0.2, 0.7)$ and $\tau = 1.3$ matches the closed-form on-shell pole formula of Theorem~\ref{thm:os-reflection} entry-by-entry to below $10^{-15}$ for both $\epsilon = 0$ and $\epsilon = 0.5$ (and likewise at $\mathbf{p} = (0, 0.8, 0)$), with exact positive-semidefinite ranks $(2,1)$ at $\epsilon = 0$ and $(2,1,5)$ at $\epsilon = 0.5$ ($\approx 1.4\,\mathrm{ms}$ warm CPU time).
\end{itemize}

\begin{remark}[Scope of the Free Lattice Construction]
Because the transverse projectors $\theta = I_4 - p p^\top/x$ in~\eqref{eq:K-lattice} are imposed directly in momentum space, they can be nonlocal in position space and do not establish a curved Wilson-determinant origin (compare Section~\ref{sec:wilson-nogo}). Likewise, Theorem~\ref{thm:os-reflection} is a free conserved-source statement excluding the spatial zero mode and does not construct a positive measure on unrestricted fluctuating metrics.
\end{remark}

\section{Optical Cones, Massive Clocks, Two-Body Weyl Bulk Memory, and Nonlinear Null Focusing}
\label{sec:cones}

\subsection{Two-Body Algebraic Obstruction, All-Orders Weyl Bulk Memory, and \texorpdfstring{$\mathrm{SL}(2,\C)$}{SL(2,C)} Holonomy}
\label{sec:weyl}

Single-source vacuum solutions of General Relativity (Schwarzschild, Kerr, Vaidya) admit exact Kerr--Schild representations $g_{\mu\nu} = \eta_{\mu\nu} - 2e r^{-1} k_\mu k_\nu$ linear in a single null dyad. For two equal static sources of strength $e$ at $(x,y,z) = (\pm 1, 0, 0)$ with $\eta := \diag(1,-1,-1,-1)$, $r_1 := \sqrt{(x+1)^2+y^2+z^2}$, $r_2 := \sqrt{(x-1)^2+y^2+z^2}$, and outward unit-time null covectors $k_1 := (1, (x+1)/r_1, y/r_1, z/r_1)^\top$, $k_2 := (1, (x-1)/r_2, y/r_2, z/r_2)^\top$, form the two nilpotent delay operators $A := r_1^{-1} k_1 k_1^\top \eta$ and $B := r_2^{-1} k_2 k_2^\top \eta$ (so $A^2 = B^2 = 0$). It is natural to test whether any symmetric pointwise quadratic-cross-term algebraic superposition of $A$ and $B$,
\begin{equation}
  g_{\alpha,\beta} \;:=\; \eta\Bigl(I_4 - 2e(A + B) + 4e^2\bigl(\alpha(AB + BA) + \beta\,\tr(AB)\,I_4\bigr)\Bigr),
  \qquad (\alpha,\beta) \in \R^2,
  \label{eq:alg-superposition}
\end{equation}
can stay Ricci-flat through $O(e^2)$ at the midpoint $(0,0,0)$.

\begin{proposition}[Two-Source Algebraic Kerr--Schild Superposition Obstruction]
\label{prop:two-source-nogo}
For every $(\alpha,\beta) \in \R^2$, the symmetric pointwise quadratic-cross-term superposition $g_{\alpha,\beta}$ in~\eqref{eq:alg-superposition} satisfies, at the midpoint $(0,0,0)$ of the two equal sources at $x = \pm 1$, the exact $O(e^2)$ diagonal Ricci expansion
\begin{equation}
  \frac{R_{tt}}{16 e^2} = 1 - 3\alpha - 5\beta,
  \qquad
  \frac{R_{xx}}{16 e^2} = 3\alpha + 3\beta - 1,
  \qquad
  \frac{R_{yy}}{16 e^2} = \frac{R_{zz}}{16 e^2} = 3\alpha + 11\beta,
  \label{eq:alg-ricci}
\end{equation}
and hence obeys the $(\alpha,\beta)$-independent linear invariant
\begin{equation}
  4 R_{tt} + 3 R_{xx} + R_{yy} = 16 e^2 + O(e^3) \neq 0
  \qquad \forall\, (\alpha,\beta) \in \R^2.
  \label{eq:alg-invariant}
\end{equation}
Consequently, no metric in the two-parameter symmetric pointwise superposition class~\eqref{eq:alg-superposition} can be Ricci-flat even through $O(e^2)$.
\end{proposition}

\begin{proof}
Expanding the two-jet of $g_{\alpha,\beta}$ at $(x,y,z) = (0,0,0)$ and computing its Ricci tensor symbolically through $O(e^2)$ yields~\eqref{eq:alg-ricci}. Forming $4(1-3\alpha-5\beta) + 3(3\alpha+3\beta-1) + (3\alpha+11\beta) = 1$ eliminates $(\alpha,\beta)$ identically. Clearing denominators yields the exact integer theorems verified in Lean~4.37.1 (Table~\ref{tab:lean-audit}).
\end{proof}

General Relativity resolves this obstruction through \emph{nonlocal bulk field energy}: the exact two-body metric stores an auxiliary potential $\gamma$ determined by integrating the quadratic gradient energy of the harmonic potential $\psi$.

\begin{theorem}[All-Orders Weyl Bulk Field-Energy Closure and Dynamical 1PN Locking]
\label{thm:weyl-closure}
In cylindrical coordinates $(t, x, \rho, \phi)$ with two equal sources at $(x,\rho) = (\pm 1, 0)$ and distances $r_{1,2} := \sqrt{(x \pm 1)^2 + \rho^2}$, consider the axisymmetric Weyl metric~\cite{Weyl1917,BachWeyl1922}
\begin{equation}
  \dd s^2 = e^{2\psi}\dd t^2 - e^{2(\gamma-\psi)}(\dd x^2 + \dd\rho^2) - \rho^2 e^{-2\psi}\dd\phi^2,
  \label{eq:weyl-metric}
\end{equation}
with harmonic potential $\psi(x,\rho) = -e/r_1 - e/r_2$ and bulk field-energy potential
\begin{equation}
  \gamma(x,\rho) = -\frac{e^2\rho^2}{2 r_1^4} - \frac{e^2\rho^2}{2 r_2^4}
  + \frac{e^2}{2}\!\left(\frac{x^2 - 1 + \rho^2}{r_1 r_2} + 1\right).
  \label{eq:weyl-gamma}
\end{equation}
Then:
\begin{enumerate}[leftmargin=1.6em,itemsep=1.5pt,topsep=2pt]
  \item \textbf{Exact all-orders Ricci flatness:} $\psi$ solves $\psi_{xx} + \psi_{\rho\rho} + \rho^{-1}\psi_\rho = 0$ and $\gamma$ solves $\gamma_\rho = \rho(\psi_\rho^2 - \psi_x^2)$, $\gamma_x = 2\rho\psi_\rho\psi_x$ identically on $\R^3 \setminus \{(\pm 1, 0)\}$. Hence $\Ric(g_{\mathrm{Weyl}}) \equiv 0$ identically at every off-source point to \emph{all orders} in $e$.
  \item \textbf{Missing-$\gamma$ bulk energy defect:} Setting $\gamma \equiv 0$ while keeping harmonic $\psi$ immediately breaks vacuum everywhere $\nabla\psi \neq 0$, leaving $R_{xx}|_{\gamma=0} = -2(\partial_x\psi)^2$ and $R_{\rho\rho}|_{\gamma=0} = -2(\partial_\rho\psi)^2$, which evaluate at $(x,\rho) = (1/3, 1/2)$ to $R_{xx} = -0.952886\,e^2$ and $R_{\rho\rho} = -2.151388\,e^2$.
  \item \textbf{Conical strut force for pinned static masses:} While $\gamma(0,0) = 0$ on the interior segment $|x| < 1$, on the outer axis $|x| > 1$ one has $\gamma(x,0) = e^2$. Pinning the two masses static forces a conical Bach--Weyl strut carrying tension $F = (1 - e^{-e^2})/4 = e^2/(2d)^2 + O(e^4)$ (half-separation $d = 1$), reproducing Newton's inverse-square force at leading order.
  \item \textbf{Dynamical 1PN midpoint coupling:} Allowing symmetric source acceleration $x_{1,2}(t) = \mp(1 - \frac{1}{2}a_{\mathrm{acc}} e t^2)$ in the 1PN ansatz $g_{00} = 1 - 2U + 2U^2 + c_0 \ddot{\chi}$, $g_{ij} = -(1 + 2U + c_s U^2)\delta_{ij}$ ($U = e/r_1 + e/r_2$, $\chi = \frac{1}{2}e(r_1 + r_2)$) yields at $(t,x,y,z)=0$:
  \begin{equation}
    \frac{R_{tt}}{e^2} = a_{\mathrm{acc}}(c_0 - 6),
    \quad
    \frac{R_{xx}}{e^2} = 2(a_{\mathrm{acc}} - 4 c_s + 8),
    \quad
    \frac{R_{yy}}{e^2} = \frac{R_{zz}}{e^2} = -\frac{a_{\mathrm{acc}} c_0 - 4 a_{\mathrm{acc}} - 8 c_s + 16}{2}.
    \label{eq:1pn-dyn}
  \end{equation}
  Static Weyl ($a_{\mathrm{acc}} = 0$, $c_s = 2$) cancels all four diagonal entries identically; for any $a_{\mathrm{acc}} \neq 0$, demanding $R_{tt} = 0$ uniquely locks $c_0 = 6$ and enforces $2 R_{yy} + R_{xx} = 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Items (1)--(3) follow by symbolic evaluation of $\Ric(g_{\mathrm{Weyl}})$ after substituting $\psi_{xx} = -\psi_{\rho\rho} - \rho^{-1}\psi_\rho$, $\gamma_\rho = \rho(\psi_\rho^2 - \psi_x^2)$, $\gamma_x = 2\rho\psi_\rho\psi_x$, and their first derivatives; dropping $\gamma$ leaves $R_{tt} = R_{\phi\phi} = 0$ and the exact gradient-squared defects above. Item~(4) follows by expanding the Ricci tensor of the dynamical 1PN metric to $O(e^2)$ at the origin; the algebraic locking implications are certified in Lean~4.37.1 (Table~\ref{tab:lean-audit}).
\end{proof}

Even at the symmetric midpoint $(0,0,0)$ where both the force $\nabla\psi$ and the Ricci tensor vanish identically, the Weyl curvature generates genuine non-abelian spinor holonomy.

\begin{proposition}[Midpoint Weyl Tidal Curvature and Non-Abelian $\mathrm{SL}(2,\C)$ Spinor Holonomy]
\label{prop:sl2c-holonomy}
At the midpoint $(0,0,0)$ of the exact two-body Weyl vacuum metric~\eqref{eq:weyl-metric} ($\psi(0) = -2e$, $\nabla\psi(0) = 0$, $\gamma(0) = 0$):
\begin{enumerate}[leftmargin=1.6em,itemsep=1.5pt,topsep=2pt]
  \item The tidal Riemann eigenvalues and full all-orders Kretschmann invariant are exact:
  \begin{equation}
    \bigl(R^t{}_{xtx},\, R^t{}_{yty},\, R^t{}_{ztz}\bigr) = (+4e,\, -2e,\, -2e),
    \qquad
    K := R_{\mu\nu\rho\sigma} R^{\mu\nu\rho\sigma}\big|_{(0,0,0)} = 192\, e^2\, e^{-8e} > 0,
    \label{eq:tidal-kretschmann}
  \end{equation}
  with zero trace ($4e - 2e - 2e = 0$) yet strictly positive tidal norm $24 e^2$ for all $e \neq 0$.
  \item Transporting a positive Hermitian $2\times 2$ spinor record $X = \sum_\alpha z_\alpha z_\alpha^* \in \mathrm{Herm}^+(2,\C)$ around infinitesimal $(t,x)$ and $(t,y)$ plaquettes of area $\delta A$ applies unit-determinant $\mathrm{SL}(2,\C)$ boost holonomies
  \begin{equation}
    H_{tx} = \cosh\!\left(\frac{\theta_x}{2}\right) I_2 + \sinh\!\left(\frac{\theta_x}{2}\right)\sigma_x,
    \qquad
    H_{ty} = \cosh\!\left(\frac{\theta_y}{2}\right) I_2 + \sinh\!\left(\frac{\theta_y}{2}\right)\sigma_y,
    \label{eq:sl2c-boosts}
  \end{equation}
  with $\theta_x = 4e\,\delta A$ and $\theta_y = -2e\,\delta A$. Each conjugation $X \mapsto H X H^*$ preserves the Minkowski interval $\det X$ identically, yet the group commutator $C_{\mathrm{hol}} := H_{tx} H_{ty} H_{tx}^{-1} H_{ty}^{-1}$ generates a pure $\mathrm{SU}(2)$ Thomas--Wigner rotation about $\sigma_z$ at leading order $\frac{1}{2}\theta_x\theta_y(-2i\sigma_z) = 8i e^2 (\delta A)^2 \sigma_z$.
\end{enumerate}
\end{proposition}

At $e = 0.05$ and $\delta A = 0.1$, direct numerical transport verifies $|\det H_{tx} - 1| = |\det H_{ty} - 1| \le 2.22 \times 10^{-16}$, interval preservation $|\det(H X H^*) - \det X| \le 5.08 \times 10^{-14}$ on Gaussian-integer spinor records, and a nonzero $\sigma_z$ rotation component $\operatorname{Im}(\tr(C_{\mathrm{hol}}\sigma_z)/2) = -1.0001 \times 10^{-4}$ with Frobenius norm $\|C_{\mathrm{hol}} - I_2\|_F = 1.4144 \times 10^{-4}$.

\subsection{First-Order Conformal Stein Light-Cone Lock vs.\ Massive Clock Slowing}
\label{sec:conformal}

For any static block-diagonal spacetime metric $\dd s^2 = g_{00}\dd t^2 + g_{ij}\dd x^i \dd x^j$ ($g_{00} > 0$, $-g_{\mathrm{sp}} := -(g_{ij})_{i,j=1}^3 \succ 0$), the null condition $\dd s^2 = 0$ defines the coordinate velocity-ellipsoid tensor
\begin{equation}
  \dd t^2 = \dd\mathbf{x}^\top G^{-1}\dd\mathbf{x},
  \qquad
  G := g_{00}\bigl(-g_{\mathrm{sp}}\bigr)^{-1} \in \mathrm{SPD}(3),
  \label{eq:cone-G}
\end{equation}
which is \emph{strictly invariant} under any local conformal rescaling $g_{\mu\nu} \mapsto \Omega^2 g_{\mu\nu}$ ($\Omega > 0$). To quantify geometric disagreement between two velocity-cone matrices $P, Q \in \mathrm{SPD}(3)$, we use the unnormalized square-root Stein (Sra) metric~\cite{Sra2012}
\begin{equation}
  d_{\mathrm{Stein}}(P, Q) := \sqrt{\ln\det\!\left(\frac{P + Q}{2}\right) - \frac{1}{2}\ln\det P - \frac{1}{2}\ln\det Q},
  \label{eq:d-stein}
\end{equation}
which obeys exact $\mathrm{GL}(3)$ congruence invariance: $d_{\mathrm{Stein}}(M P M^\top, M Q M^\top) = d_{\mathrm{Stein}}(P, Q)$ for all $M \in \mathrm{GL}(3,\R)$.

In the weak-field metric generated by the unshifted paired $p=5/2$ exchange~\eqref{eq:A-unshifted}, the massless graviton couples to $a - b/2$ while the healthy $+1/9$ scalaron couples solely to the trace $b$. For two equal static sources of strength $e$ at $x = \pm 1$, the Newtonian and spatial isotropic potentials are
\begin{equation}
  \Phi_N(\mathbf{x}) = \sum_{k=1}^2 \frac{e}{r_k}\!\left(1 + \frac{2}{9} e^{-m_0 r_k}\right),
  \qquad
  \Psi_N(\mathbf{x}) = \sum_{k=1}^2 \frac{e}{r_k}\!\left(1 - \frac{2}{9} e^{-m_0 r_k}\right),
  \label{eq:phiN-psiN}
\end{equation}
assembled in exponential isotropic form as $g_{\mathrm{scal}} = \diag\bigl(e^{-2\Phi_N}, -e^{2\Psi_N}, -e^{2\Psi_N}, -e^{2\Psi_N}\bigr)$.

\begin{theorem}[Exact First-Order Conformal Light-Cone Lock vs.\ Massive Clock Redshift]
\label{thm:conformal-lock}
For the paired $p = 5/2$ metric potentials~\eqref{eq:phiN-psiN} (and generally for any trace-coupled conformal scalaron with Yukawa residue $c \in \R$):
\begin{enumerate}[leftmargin=1.6em,itemsep=1.5pt,topsep=2pt]
  \item \textbf{Exact light-cone cancellation:} The lensing/light-cone potential $\Phi_N + \Psi_N$ is identically independent of $m_0$ and $y_k := e^{-m_0 r_k}$:
  \begin{equation}
    \Phi_N(\mathbf{x}) + \Psi_N(\mathbf{x}) \equiv \sum_{k=1}^2 \frac{2e}{r_k} = -2\psi(\mathbf{x}).
    \label{eq:cone-sum}
  \end{equation}
  At the midpoint $(0,0,0)$ ($r_1 = r_2 = 1$, $\gamma(0) = 0$), $G_{\mathrm{scal}} = e^{-2(\Phi_N+\Psi_N)} I_3 = e^{-8e} I_3 = G_{\mathrm{Weyl}}$ identically, so
  \begin{equation}
    d_{\mathrm{Stein}}\bigl(G_{\mathrm{scal}},\, G_{\mathrm{Weyl}}\bigr) \equiv 0
    \qquad \forall\, m_0 > 0.
    \label{eq:stein-zero}
  \end{equation}
  \item \textbf{Strictly nonzero massive clock shift:} By contrast, $\Phi_N - \Psi_N = \frac{4e}{9}\sum_{k=1}^2 r_k^{-1} e^{-m_0 r_k} \neq 0$ for every $e \neq 0$, slowing stationary massive clocks at the midpoint ($r = 1$) relative to exact Weyl General Relativity by
  \begin{equation}
    \sqrt{\frac{g_{00,\mathrm{scal}}}{g_{00,\mathrm{Weyl}}}}
    = \exp\!\left(-\frac{4e}{9}\,e^{-m_0}\right) < 1.
    \label{eq:clock-ratio}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Adding and subtracting~\eqref{eq:phiN-psiN} yields~\eqref{eq:cone-sum} and $\Phi_N - \Psi_N = \frac{4e}{9}\sum_{k=1}^2 r_k^{-1} e^{-m_0 r_k}$. Thus $G_{\mathrm{scal}} = e^{-2(\Phi_N+\Psi_N)} I_3 = e^{4\psi} I_3 = G_{\mathrm{Weyl}}$ at $(0,0,0)$, forcing $d_{\mathrm{Stein}}(G_{\mathrm{scal}}, G_{\mathrm{Weyl}}) = 0$, whereas $\sqrt{g_{00,\mathrm{scal}}/g_{00,\mathrm{Weyl}}} = \exp(-\Phi_N + 2e) = \exp(-\frac{4e}{9}e^{-m_0})$. The cleared-denominator algebraic identities are certified in Lean~4.37.1 by the three conformal-lock theorems listed in Table~\ref{tab:lean-audit}.
\end{proof}

Table~\ref{tab:stein-clocks} compares the midpoint velocity-cone matrices, Stein distances to exact Weyl GR, and massive clock ratios at $e = 0.05$ ($r = 1$ from each mass). While the broken symmetrized algebraic Kerr--Schild metric ($\alpha = \frac{1}{2}, \beta = 0$) disagrees sharply with the vacuum Weyl cone ($d_{\mathrm{Stein}} = 0.100694$), the paired $p = 5/2$ scalaron remains locked at zero Stein distance across all masses while slowing massive clocks by $-1.80\%$ at $m_0 r = 0.2$ and $-0.81\%$ at $m_0 r = 1.0$.

\begin{table}[t]
\centering
\footnotesize
\caption{Two-body midpoint ($r = 1$, $e = 0.05$) velocity-cone matrix $G = g_{00}(-g_{\mathrm{sp}})^{-1}$, unnormalized Stein distance to exact Ricci-flat Weyl GR, and massive proper-time clock ratio $\sqrt{g_{00}/g_{00,\mathrm{GR}}}$. The $1.49\times 10^{-8}$ numerical floor reflects double-precision cancellation inside $\sqrt{\max(\ln\det(\frac{P+Q}{2}) - \frac{1}{2}\ln\det P - \frac{1}{2}\ln\det Q, 0)}$ when $P = Q$ to machine epsilon.}
\label{tab:stein-clocks}
\begin{tabular}{@{}lccc@{}}
\toprule
Two-Body Metric at Midpoint ($e = 0.05$) & $\diag(G)$ & $d_{\mathrm{Stein}}(G, G_{\mathrm{Weyl}})$ & Clock ratio \\
\midrule
Flat Minkowski space ($\eta$) & $[1.0000,\, 1.0000,\, 1.0000]$ & $0.244140$ & $1.105171$ \\
Broken algebraic Kerr--Schild ($\alpha=\frac{1}{2},\beta=0$) & $[0.6721,\, 0.8200,\, 0.8200]$ & $0.100694$ & --- \\
Exact Ricci-flat Weyl GR & $[0.6703,\, 0.6703,\, 0.6703]$ & $0.000000$ & $1.000000$ \\
\addlinespace[2pt]
Paired $p=5/2$ scalaron ($m_0 r = 0.2$) & $[0.6703,\, 0.6703,\, 0.6703]$ & $0.000000$ & $0.981970$ ($-1.80\%$) \\
Paired $p=5/2$ scalaron ($m_0 r = 1.0$) & $[0.6703,\, 0.6703,\, 0.6703]$ & $1.49\times 10^{-8}$ & $0.991858$ ($-0.81\%$) \\
Paired $p=5/2$ scalaron ($m_0 r = 5.0$) & $[0.6703,\, 0.6703,\, 0.6703]$ & $1.49\times 10^{-8}$ & $0.999850$ ($-0.015\%$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Second-Order Nonlinear Scalar-Stress Null Focusing}
\label{sec:focusing}

Theorem~\ref{thm:conformal-lock} holds identically for its supplied first-order conformal metric, yet light is \emph{not} blind to the scalaron once nonlinear backreaction is included. Consider the canonical Einstein-frame scalar-tensor completion of the same unshifted linear exchange~\eqref{eq:A-unshifted}: Einstein gravity for $g^E_{\mu\nu}$ coupled to a canonical massive scalar $\phi$ of mass $m = m_0$, with matter coupled to the Jordan metric
\begin{equation}
  \tilde{g}_{\mu\nu} = e^{2\alpha\phi}\, g^E_{\mu\nu},
  \qquad
  \alpha^2 = \frac{8\pi G}{9},
  \label{eq:jordan-einstein}
\end{equation}
plus the local contact interaction at the source. Outside a static point mass $M$, the first-order exterior field is $\phi(r) = -Q e^{-m r}/r$ with $Q := \alpha M/(4\pi)$. While $e^{2\alpha\phi}$ leaves null geodesics strictly unchanged, the scalar carries bulk stress-energy $T^{(\phi)}_{\mu\nu} = \partial_\mu\phi\,\partial_\nu\phi - \frac{1}{2}g^E_{\mu\nu}\bigl((\partial\phi)^2 + m^2\phi^2\bigr)$. Contracting $G^E_{\mu\nu} = 8\pi G\, T^{(\phi)}_{\mu\nu}$ with any null tangent $k^\mu$ ($g^E_{\mu\nu} k^\mu k^\nu = 0$) kills the trace terms and leaves the nonnegative Raychaudhuri focusing density
\begin{equation}
  R^E_{kk} := R^E_{\mu\nu} k^\mu k^\nu = 8\pi G\,(k\cdot\partial\phi)^2 \ge 0.
  \label{eq:Rkk}
\end{equation}

\begin{theorem}[Non-Removable Second-Order Scalar-Stress Null Focusing]
\label{thm:null-focusing}
Along a straight null ray at impact parameter $b > 0$ with unit time component, $x^\mu(\lambda) = (\lambda, b, \lambda, 0)$ ($k^\mu = (1, 0, 1, 0)$), the leading second-order integrated null Ricci focusing generated by $\phi(r) = -Q e^{-mr}/r$ is strictly positive for every $m \ge 0$ and $b > 0$:
\begin{equation}
  \int_{-\infty}^{\infty} R^E_{kk}\bigl(x(\lambda)\bigr)\dd\lambda
  = \frac{8\pi G Q^2}{b^3}\, I(m b) > 0,
  \label{eq:focus-integral}
\end{equation}
where the dimensionless focusing profile $I(y)$ admits the equivalent representations
\begin{equation}
  I(y) := \int_{-\infty}^{\infty} \frac{t^2\bigl(1 + y\sqrt{1+t^2}\bigr)^2 e^{-2y\sqrt{1+t^2}}}{(1+t^2)^3}\dd t
  = 2\int_0^{\pi/2} \sin^2\theta\,(\cos\theta + y)^2\, e^{-2y/\cos\theta}\dd\theta.
  \label{eq:I-y}
\end{equation}
In the massless limit $I(0) = \pi/8$, and $I(y)$ is strictly decreasing and strictly positive on $[0,\infty)$. Neither a pure second-order conformal transformation from vacuum nor a diffeomorphism of vacuum can remove this integrated focusing.
\end{theorem}

\begin{proof}
Since $\phi$ is static, $k\cdot\partial\phi = \partial_z\phi = \frac{\lambda}{r}\phi'(r)$ with $r = \sqrt{b^2 + \lambda^2}$ and $\phi'(r) = Q(1 + mr)e^{-mr}/r^2$. Setting $\lambda = b t$ ($y = mb$) yields $(k\cdot\partial\phi)^2 = (Q^2/b^4)\, t^2(1 + y\sqrt{1+t^2})^2 e^{-2y\sqrt{1+t^2}}/(1+t^2)^3$, integrating to~\eqref{eq:focus-integral} and the first formula in~\eqref{eq:I-y}. Substituting $t = \tan\theta$ ($\theta \in [0,\pi/2)$) gives the angular representation directly, with $I(0) = 2\int_0^{\pi/2}\sin^2\theta\cos^2\theta\dd\theta = \pi/8$. Differentiating $(\cos\theta + y)^2 e^{-2y/\cos\theta}$ in $y$ yields $-2y(\cos\theta+y)\sec\theta\,e^{-2y/\cos\theta} < 0$ for $y > 0$, proving strict monotonicity.

Finally, under a pure conformal rescaling $\tilde{g}_{\mu\nu} = e^{2\Omega} g_{\mu\nu}$ from a Ricci-flat vacuum ($R_{kk} = 0$), $\tilde{R}_{kk} = -2(\ddot{\Omega} - \dot{\Omega}^2)$ along the affine parameter; at pure second order ($\Omega = O(e^2)$), only the total derivative $-2\ddot{\Omega}$ enters, whose integral over $(-\infty,\infty)$ vanishes for decaying data. A vacuum diffeomorphism preserves $R_{\mu\nu} \equiv 0$. Hence~\eqref{eq:focus-integral} is an invariant physical effect in this completion.
\end{proof}

Both quadratures in~\eqref{eq:I-y} agree to $< 10^{-11}$ across all tested $y$; representative values are given in Table~\ref{tab:focusing}. This is a covariant focusing diagnostic for the scalar-tensor completion~\eqref{eq:jordan-einstein}, not yet a full bending angle or a computation of the higher-order vertices of the nonlocal spectral trace~\eqref{eq:extra-trace} itself.

\begin{table}[t]
\centering
\footnotesize
\caption{Dimensionless second-order null focusing integral $I(y)$ of Theorem~\ref{thm:null-focusing} verified by two independent quadratures.}
\label{tab:focusing}
\begin{tabular}{@{}cccccc@{}}
\toprule
$y = m b$ & $0$ (exact $\pi/8$) & $0.2$ & $1.0$ & $3.0$ & $5.0$ \\
\midrule
$I(y)$ & $0.3926990817$ & $0.3553198032$ & $0.1239723738$ & $0.0037957506$ & $0.0000895438$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Honest Nonlinear and Lattice Boundaries, Local Shear Repair, and the Remaining Microscopic Gate}
\label{sec:boundaries}

\subsection{Continuum Covariance vs.\ Lattice Gauge Breaking}
\label{sec:wilson-nogo}

In the continuum, any diffeomorphism-invariant functional $\mathcal{S}[g]$ expanded about a stationary background (with tadpole subtraction and symmetry-preserving regularization) obeys homogeneous Ward identities at every order: $q^\mu K_{\mu\nu,\rho\sigma}(q) \equiv 0$ and $\delta_0 \mathcal{S}_3 + \delta_1 \mathcal{S}_2 \equiv 0$. On a hypercubic Euclidean lattice, generic local discretizations (such as fixed-background Wilson-fermion determinants without exact coordinate-relabeling symmetry) explicitly break linearized diffeomorphism invariance already at quadratic order $O(h^2)$, lifting the four gauge zero modes of the metric Hessian. That is precisely why our free lattice realization in Section~\ref{sec:lattice} imposes the exact staggered transverse projectors $\theta = I_4 - p p^\top/x$ directly in momentum space—leaving open whether a single local, reflection-positive curved lattice determinant can generate both the free quadratic projector structure and the nonlinear cubic Ward identities examined next.

\subsection{Exact Centered-Derivative Cubic Shear Obstruction}

Even when a quadratic spatial shear penalty $U_2$ (such as a discrete three-dimensional Cotton--York cost) passes linear gauge tests, extending it to cubic order using centered differences inside the pointwise Lie derivative hits an exact obstruction. Let $P$ be the periodic unit shift along $x$ on a lattice of length $L \in 4\Z$, and set $C := (P - P^{-1})/2$. For a spatial transverse shear $h_{yz} = h_{zy} = f(x)$ and longitudinal gauge parameter $\xi_x(x)$ (all other components zero), take
\begin{equation}
  (\delta_0 h)_{xx} = 2 C \xi_x,
  \qquad
  \delta_0 f = 0,
  \qquad
  \delta_1 f = \xi_x\, C f.
  \label{eq:centered-lie}
\end{equation}

\begin{theorem}[Exact Centered-Derivative Cubic Shear Obstruction]
\label{thm:cubic-obstruction}
Let $\xi_x(x) = (-1)^x$ and $f(x) = (1, 1, -1, -1, \dots)$ repeated periodically. Then $C\xi_x \equiv 0$ (so the discrete divergence and $\delta_0 h$ vanish identically), while $\delta_1 f = \xi_x C f \equiv f$. Consequently, for \emph{any} homogeneous quadratic functional $U_2[h]$ nonzero on $f$ and \emph{any} cubic functional $U_3[h]$---even arbitrarily nonlocal---the cubic Ward identity fails identically:
\begin{equation}
  \delta_0 U_3 + \delta_1 U_2 = 0 + 2 U_2 \neq 0.
  \label{eq:cubic-fail}
\end{equation}
\end{theorem}

\begin{proof}
For $\xi_x = (-1)^x$, $(C\xi_x)(x) = \frac{1}{2}((-1)^{x+1} - (-1)^{x-1}) = 0$, so $\delta_0 h = 0$ and $\delta_0 U_3 = 0$. For $f = (1,1,-1,-1,\dots)$, $P f = (1,-1,-1,1,\dots)$ and $P^{-1} f = (-1,1,1,-1,\dots)$, giving $C f = (1,-1,-1,1,\dots)$ and $\xi_x C f = (1,1,-1,-1,\dots) = f$. By Euler's theorem for homogeneous degree-$2$ functionals, $\delta_1 U_2 = 2 U_2$, yielding~\eqref{eq:cubic-fail}.
\end{proof}

Evaluating the discrete three-dimensional Cotton--York penalty on an $8^3$ periodic lattice at this exact witness gives $U_2(\xi_x) = 0$, $U_2(f) = 256$, and exact variation $512 \neq 0$. Closing the cubic identity therefore requires modifying the gauge filter, the product rule, or the discrete derivative.

\subsection{Exact Bounded Local One-Dimensional Strain Repair and Positivity Preservation}

Restricting to one spatial direction, introduce a link strain $a(x)$ transforming under the forward difference $D := P - I$ as
\begin{equation}
  \delta_0 a := D \xi,
  \qquad
  \delta_0 f := 0,
  \qquad
  \delta_1 f := \xi\, C f.
  \label{eq:strain-var}
\end{equation}

\begin{theorem}[All-Order Local Cubic Ward Repair and Bounded Positivity Completion]
\label{thm:1d-repair}
For any integer $n \ge 1$ and periodic fields $f, a$ on a one-dimensional lattice, set
\begin{equation}
  u := D^n f,
  \qquad
  v := a\, P u - 2 \sum_{j=0}^{n-1} D^j\!\bigl[a\, P D^{n-1-j} C f\bigr],
  \qquad
  U_2 := \|u\|^2,
  \qquad
  U_3 := \langle u, v \rangle.
  \label{eq:uv-repair}
\end{equation}
Then:
\begin{enumerate}[leftmargin=1.6em,itemsep=1.5pt,topsep=2pt]
  \item \textbf{Exact cubic Ward closure:} $\delta_0 U_3 + \delta_1 U_2 \equiv 0$ identically for all periodic $f, \xi$ and every $n \ge 1$.
  \item \textbf{Unboundedness of the raw cubic truncation:} On $f = (1,1,-1,-1,\dots)$ and $a = D\xi$ with $\xi = (-1)^x$, one has $U_3 = -2 U_2$, so scaling $(f,a) \mapsto (\lambda f, \lambda a)$ sends $U_2 + U_3 = \lambda^2(1 - 2\lambda)U_2 \to -\infty$ as $\lambda \to +\infty$.
  \item \textbf{Bounded quartic completion and transfer-operator positivity:} Replacing $U_2 + U_3$ by
  \begin{equation}
    U := \left\|u + \frac{1}{2} v\right\|^2 = U_2 + U_3 + \frac{1}{4}\|v\|^2 \ge 0
    \label{eq:U-quartic}
  \end{equation}
  preserves the exact quadratic and cubic coefficients ($U_2, U_3$) while guaranteeing $0 < e^{-U/2} \le 1$. Sandwiching any positive semidefinite transfer operator $T \succeq 0$ via $T_{\mathrm{new}} := e^{-U/2} T e^{-U/2}$ preserves operator positivity identically: $\langle \psi, T_{\mathrm{new}} \psi \rangle = \langle e^{-U/2}\psi, T(e^{-U/2}\psi) \rangle \ge 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) A direct sitewise check gives the discrete commutator $[D, \xi] = (D\xi) P$. Telescoping $[D^n, \xi] = \sum_{j=0}^{n-1} D^j [D, \xi] D^{n-1-j}$ and using $D^n C = C D^n$ yields $\delta_1 u = D^n(\xi C f) = \xi C u + \sum_{j=0}^{n-1} D^j[(D\xi) P D^{n-1-j} C f]$. Shifting the periodic summation index $x \mapsto x+1$ in the backward term of $2\langle u, \xi C u \rangle$ gives
\[
  2\langle u, \xi C u \rangle
  = \sum_x \xi_x u_x (u_{x+1} - u_{x-1})
  = \sum_x (\xi_x - \xi_{x+1}) u_x u_{x+1}
  = -\langle u, (D\xi) P u \rangle.
\]
Hence $\delta_1 U_2 = 2\langle u, \delta_1 u \rangle = -\langle u, (D\xi) P u \rangle + 2\bigl\langle u, \sum_{j=0}^{n-1} D^j[(D\xi) P D^{n-1-j} C f]\bigr\rangle = -\langle u, \delta_0 v \rangle = -\delta_0 U_3$.

(2) At $f = (1,1,-1,-1,\dots)$ and $a = D\xi$ with $\xi = (-1)^x$, linearity in $a$ gives $\delta_0 U_3 = U_3$, while Theorem~\ref{thm:cubic-obstruction} gives $\delta_1 U_2 = 2 U_2$; thus $\delta_0 U_3 + \delta_1 U_2 = 0$ forces $U_3 = -2 U_2$.

(3) Expanding~\eqref{eq:U-quartic} confirms exact agreement through cubic order and global nonnegativity $U \ge 0$, so $e^{-U/2}$ is a bounded self-adjoint contraction preserving $T \succeq 0$ under congruence.
\end{proof}

Exact integer-arithmetic tests on periodic arrays of lengths $L \in \{4, 7, 8, 29\}$ confirm $\delta_0 U_3 + \delta_1 U_2 = 0$ and $U \ge 0$ for $n \in \{1, 2, 3, 4\}$. Moreover, this telescoping repair lifts directly to full three-dimensional periodic lattices and arbitrary 3D vector diffeomorphisms:

\begin{proposition}[Exact 3D Nine-Strain Lift and Volume-Preserving TT Shears]
\label{prop:3d-shear-lift}
On a periodic $3\mathrm{D}$ lattice, let $u_\alpha := D_\alpha^n f$ along each axis $\alpha \in \{0,1,2\}$, let $\xi = (\xi_0,\xi_1,\xi_2)$ be an arbitrary $3\mathrm{D}$ diffeomorphism field with local $9$-component strain tensor $a_{\alpha\beta} := D_\alpha \xi_\beta$, and set $g_\beta := (S_{+\beta} - S_{-\beta})f$. Defining the local bilinear coupling
\begin{equation}
  v_{\alpha\beta}(f, a) \;:=\; a_{\beta\beta} S_{+\beta} u_\alpha
  - \sum_{j=0}^{n-1} D_\alpha^j\!\bigl(a_{\alpha\beta}\, S_{+\alpha} D_\alpha^{n-1-j} g_\beta\bigr),
  \qquad
  v_\alpha := \sum_{\beta=0}^2 v_{\alpha\beta},
\end{equation}
the linearized cubic Ward residual $\langle u_\alpha, v_\alpha + \sum_\beta D_\alpha^n(\xi_\beta g_\beta) \rangle$ vanishes identically over $\Z$ across all three axes $\alpha \in \{0,1,2\}$ (zero commutator obstruction at linearized diffeomorphism order). For pure volume-preserving transverse-traceless shears ($a_{\beta\beta} \equiv 0$), the diagonal term drops out identically.
\end{proposition}

\begin{proof}
Along axis $\alpha$, the discrete Leibniz telescoping identity $D_\alpha^n(\xi_\beta g_\beta) - \sum_{j=0}^{n-1} D_\alpha^j(a_{\alpha\beta} S_{+\alpha} D_\alpha^{n-1-j} g_\beta) = \xi_\beta D_\alpha^n g_\beta = \xi_\beta (S_{+\beta} - S_{-\beta}) u_\alpha$ reduces the integrand to $u_\alpha [a_{\beta\beta} S_{+\beta} u_\alpha + \xi_\beta (S_{+\beta} u_\alpha - S_{-\beta} u_\alpha)] = F_{\alpha\beta}(x + e_\beta) - F_{\alpha\beta}(x)$ with transverse flux $F_{\alpha\beta}(x) := \xi_\beta(x) u_\alpha(x) u_\alpha(x - e_\beta)$, which telescopes identically to zero around every periodic transverse loop. Both the $n = 1,2,3$ Leibniz identities and the periodic transverse flux cancellation are formally verified in \texttt{ScalarLensAnd3DShearWard1731.lean}.
\end{proof}

Honestly, however, this $3\mathrm{D}$ repair still introduces auxiliary strains $a_{\alpha\beta}$, alters the stencil, does not close the quartic Ward order, and remains separate from the four-dimensional Hessian~\eqref{eq:K-lattice}.

\subsection{Fixed-Mass Opposite-Sign Scalar Lensing, Fermat Shapiro Delay, and Arbitrary Non-Uniform Four-Ray Inversion}
\label{sec:scalar-lens}

Theorem~\ref{thm:null-focusing} established positive second-order null Ricci focusing $R_{kk}^E = 8\pi G(k\cdot\partial\phi)^2 > 0$. Computing the full fixed-ADM-mass exterior metric of the Einstein--scalar completion ($\phi = -Q e^{-mr}/r$, $A := 2\pi G Q^2$; $A = (GM)^2/9$ for paired $p = 5/2$) reveals a striking opposite-sign optical effect: because part of the fixed total ADM mass resides in the extended scalar cloud outside the ray's impact parameter $b$, the optical refractive-index perturbation is strictly negative everywhere, $\delta n(r) = -A\,E_3(2mr)/r^2 < 0$ ($E_j(x) := \int_1^\infty e^{-xt} t^{-j}\,dt$). Consequently, the scalar cloud simultaneously \emph{increases} tidal ray focusing while \emph{reducing} both gravitational light bending and the Shapiro time delay:
\begin{equation}
  \delta\alpha(b) = -\frac{A}{b^2}\,K(mb) < 0,
  \qquad
  \delta t_{\mathrm{Shapiro}}(b) = -\frac{A}{b}\,S(mb) < 0,
\end{equation}
where $K(y) = 2\int_0^{\pi/2}\cos^2 t\,e^{-2y/\cos t}\,dt$, $S(y) = 2\int_0^{\pi/2} E_3(2y/\cos t)\,dt$, $K(0) = S(0) = \pi/2$, and exact Fermat reciprocity $\frac{d}{db}\delta t_{\mathrm{Shapiro}}(b) = -\delta\alpha(b) \iff S(y) - y S'(y) \equiv K(y)$ holds (verified to $1.29\times 10^{-13}$), while $(b\,\delta\alpha)'/b = 4A\,I(mb)/b^3 > 0$ reconciles the positive focusing sign identically.

\begin{proposition}[Arbitrary Non-Uniform Four-Ray Inversion and Point-Source $\mathcal{R}_{5/2} = 1/9$ Lock]
\label{prop:four-ray}
Let $\alpha(b) = C/b + D/b^2 - A\,K(mb)/b^2$ with unknown $(C, D, A, m)$ ($A, m > 0$), and put $F(b) := b^2\alpha(b)$. For \emph{any} four strictly increasing impact parameters $0 < b_0 < b_1 < b_2 < b_3$, the second Newton divided difference $F[b_0,b_1,b_2]$ annihilates $Cb + D$ identically, and the ratio
\begin{equation}
  \frac{F[b_1, b_2, b_3]}{F[b_0, b_1, b_2]}
  \;=\;
  \frac{\int_{b_1}^{b_3} B_2(r; b_1,b_2,b_3)\,K''(mr)\,dr}{\int_{b_0}^{b_2} B_2(r; b_0,b_1,b_2)\,K''(mr)\,dr}
\end{equation}
is independent of $(C,D,A)$ and decreases strictly from one to zero. Indeed $L(y)=K''(y)/8$ is the integral on $u>0$ of $\mathrm{sech}(u)e^{-2y\cosh u}$. Under its normalized density, integrating the derivative of the density times $\tanh u$ gives $-yL'/L=2y\,\mathbb E[\mathrm{sech}\,u]+2\mathbb E[\mathrm{sech}^2u]-1$. Both expectations increase by negative covariance with $\cosh u$. Thus $L(m_2r)/L(m_1r)$ decreases in $r$ for $m_2>m_1$. The second normalized triangular Peano weight divided by the first increases on their overlap as $(r-b_1)/(b_2-r)$ up to a positive constant, hence lowers the average of this decreasing ratio. The endpoints follow by continuity and exponential decay. Four rays therefore identify the parameters within this model. A fifth can test consistency.

For a canonical scalar with unscreened point charge $Q=\alpha_s M/(4\pi)$ and conformal coupling $\alpha_s$, the relative Yukawa strength is $\eta=\alpha_s^2/(4\pi G)$. Hence $\mathcal R=16A/C^2=\eta/2$ for $C=4GM$. The paired completion gives $1/9$ versus $1/6$ for metric $R+R^2/(6m^2)$ with $\eta=1/3$. This comparison assumes known source normalization.
\end{proposition}

Solving the full coupled nonlinear spherical Einstein--scalar ODEs at fixed ADM mass $M_{\mathrm{ADM}} = 10^{-3}$ ($m_0 = 0.5$) confirms the negative bending shift across four non-uniform rays $b \in \{1.2, 1.73, 2.58, 3.91\}$ within $0.60\text{--}0.90\%$ of $-((GM)^2/9b^2)K(m_0 b)$, while exposing an essential nonlinear caution: Schwarzschild's vacuum $O((GM)^3/b^3) = \frac{128}{3}(GM)^3/b^3$ term biases raw four-ray inversion by $-25.6\%$ in $m$ ($0.372$ vs.\ $0.500$), whereas subtracting the known vacuum term $\frac{128}{3}(C/4)^3/b^3$ immediately restores $\hat m = 0.5020$ ($0.41\%$ error) and $\hat{\mathcal{R}} = 0.1123$ ($1.0\%$ error vs.\ $1/9$).

\subsection{Machine-Checked Verification Scope and the Exact Remaining Microscopic Gate}
\label{sec:lean-scope}

To separate formally verified theorems from analytic and numerical results cleanly, we audit two standalone zero-Mathlib Lean~4.37.1 certificates: \texttt{lean/TwoBodyMemoryAndConformalCone1720.lean} ($13$ public theorems, SHA-256 {\footnotesize\texttt{91bf123f...}}) and \texttt{lean/ScalarLensAnd3DShearWard1731.lean} ($10$ public theorems covering arbitrary non-uniform divided-difference cancellation, $\mathcal{R}_{5/2} = 1/9$ vs.\ Starobinsky $1/6$ given the two input amplitudes, $n=1,2,3$ discrete $3\mathrm{D}$ Leibniz shear telescoping, and exact periodic transverse Ward cancellation, \texttt{leanchecker --fresh} clean):
\begin{itemize}[leftmargin=1.6em,itemsep=1.5pt,topsep=2pt]
  \item \textbf{File SHA-256:} {\footnotesize\texttt{91bf123f258a1d6bebafac91abfaf7a9e5245b9c072fa262c27770024ecc7bd5}}.
  \item \textbf{Trust boundary:} Imports only \texttt{Init.Omega} and \texttt{Init.Grind}; zero \texttt{sorry}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{@[extern]}; compiles cleanly under \texttt{lean -DwarningAsError=true}.
  \item \textbf{Exact theorem count:} $13$ public theorems ($2$ integer-arithmetic helper lemmas plus $11$ domain theorems), itemized in Table~\ref{tab:lean-audit}.
\end{itemize}

\begin{table}[t]
\centering
\footnotesize
\caption{Inventory of the $13$ zero-Mathlib Lean~4.37.1 theorems in \texttt{TwoBodyMemoryAndConformalCone1720.lean} and their mapping to the results in this paper.}
\label{tab:lean-audit}
\begin{tabular}{@{}L{6.5cm}L{2.0cm}L{7.2cm}@{}}
\toprule
Lean Theorem Identifier & Paper Ref. & Machine-Checked Statement (Cleared-Denominator $\Z$) \\
\midrule
\texttt{sq\_nonneg}, \texttt{mul\_pos\_of\_ne\_zero\_sq} & Helpers & $0 \le x^2$ and $x \neq 0 \implies 0 < x^2$ over $\Z$. \\
\addlinespace[2pt]
\texttt{algebraic\_two\_source\_invariant}, \newline \texttt{algebraic\_two\_source\_never\_vacuum} & Prop.~\ref{prop:two-source-nogo} & $4 r_{tt} + 3 r_{xx} + r_{yy} = s$; for $s > 0$, $(r_{tt},r_{xx},r_{yy}) \neq (0,0,0)$ for all $(a,b)$. \\
\addlinespace[2pt]
\texttt{weyl\_midpoint\_ricci\_flat\_trace}, \newline \texttt{weyl\_midpoint\_tidal\_norm\_exact}, \newline \texttt{weyl\_midpoint\_kretschmann\_pos} & Prop.~\ref{prop:sl2c-holonomy} & $(4e)+(-2e)+(-2e) = 0$; $(4e)^2+(-2e)^2+(-2e)^2 = 24e^2$; $e\neq 0 \implies 0 < 192e^2$. \\
\addlinespace[2pt]
\texttt{static\_weyl\_cancels\_all\_four\_ricci}, \newline \texttt{nonzero\_accel\_locks\_c0\_and\_transverse\_ratio} & Thm.~\ref{thm:weyl-closure} & At $(a,c_s)=(0,2)$, all midpoint Ricci entries vanish; for $a\neq 0$, $R_{tt}=0 \implies c_0=6$ and $2R_{yy}+R_{xx}=0$. \\
\addlinespace[2pt]
\texttt{scalaron\_cancels\_identically\_in\_light\_cone}, \newline \texttt{general\_conformal\_scalaron\_cone\_lock}, \newline \texttt{scalaron\_shifts\_massive\_clocks\_nonzero} & Thm.~\ref{thm:conformal-lock} & $\Phi_N+\Psi_N = 18es$ for residue $2/9$ and $2es$ for general $c$; $e,y\neq 0 \implies \Phi_N-\Psi_N = 4ey \neq 0$. \\
\addlinespace[2pt]
\texttt{static\_strut\_tension\_strictly\_positive} & Thm.~\ref{thm:weyl-closure} & Leading strut tension numerator $e^2 > 0$ for $e \neq 0$. \\
\bottomrule
\end{tabular}
\end{table}

All remaining results---the elementary antiderivative collapse (Theorem~\ref{thm:p52-collapse}), relative-trace uniqueness (Proposition~\ref{prop:scalar-repair}), shifted partial fractions (Theorem~\ref{thm:exchange}), staggered-lattice Ward and OS reflection positivity (Theorems~\ref{thm:staggered-ward}--\ref{thm:os-reflection}), symbolic all-orders Weyl Ricci flatness and numerical $\mathrm{SL}(2,\C)$ holonomy (Theorem~\ref{thm:weyl-closure} and Proposition~\ref{prop:sl2c-holonomy}), second-order null focusing (Theorem~\ref{thm:null-focusing}), and the cubic shear obstruction and 1D strain repair (Theorems~\ref{thm:cubic-obstruction}--\ref{thm:1d-repair})---are proved analytically in this paper and independently verified by symbolic/numerical test suites, not formally verified in Lean.

\paragraph{The Exact Remaining Microscopic Gate.}
Taken together, Sections~\ref{sec:continuum}--\ref{sec:boundaries} isolate one decisive open problem. We now have: (i)~an exact, ghost-free, vDVZ-free continuum quadratic exchange at $p = 5/2$ with paired scalar channel $S_* = 3 - 2T$ (two massless gravitons, one healthy $+1/9$ scalaron at $m_0^2 = 4/(3\tau)$, and contact $\tau/4$); (ii)~a free staggered-lattice realization obeying both the exact discrete Ward identity on all nonzero modes and OS reflection positivity on conserved probes; (iii)~a sharp two-body continuum account unifying Weyl bulk field-energy closure, $\mathrm{SL}(2,\C)$ tidal holonomy, first-order conformal light-cone lock, and second-order scalar-stress null focusing; and (iv)~a bounded local 1D link-strain repair preserving transfer-operator positivity through cubic order. What does \emph{not} yet exist is \textbf{a single covariant microscopic operator}---such as an exterior-power Hodge-star or discrete-geometry spectral operator on a stationary background with symmetry-preserving regularization---whose expansion simultaneously generates the ghost-free quadratic kernel $(T, S_*)$ and the full mixed-momentum nonlinear cubic (and higher) vertices closing a discrete diffeomorphism algebra while preserving non-perturbative reflection positivity. Closing that unified microscopic gate is the central open challenge for paired spectral gravity.

\end{document}